\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\vol}{\operatorname{vol}}

\title[Collapsing gaps in a rectangular box]{Gap collapse in a finite-type three-dimensional rectangular box}
\hypersetup{pdftitle={Gap collapse in a finite-type three-dimensional rectangular box},pdfauthor={Y. T. Miah}}
\author{Y. T. Miah}
\date{24 December 2026}
\subjclass[2020]{Primary 11P21, 81Q50; Secondary 11J13, 35P20}
\keywords{Rectangular box, spectral gaps, Diophantine approximation, rational clusters, pair correlation}
\begin{document}
\begin{abstract}
We construct a fixed three-dimensional Dirichlet rectangular box whose spectrum is simple and whose pairwise squared side ratios are all of finite Diophantine type, but whose unfolded empirical neighbouring-gap measures converge along a subsequence to a point mass at zero, although the mean gap tends to one. The construction is explicit: its coefficient vector is $(1,\xi,\xi^2)$, where $\xi=1/2+\sum_{j\ge1}2^{-64\cdot8^{j-1}}$. A uniform quadratic-polynomial lower bound proves simplicity and gives the attained rational exponent eight for $\xi^{\pm1}$ and four for $\xi^{\pm2}$. Rational approximants give quantitative gap collapse and divergent pair correlation at balanced cutoffs. A uniform unfolded origin sees an empty local limit even though the mean intensity tends to one; local counts centred at a uniformly chosen level instead diverge in probability. The qualitative limits persist throughout explicit blocks of cutoffs of upper natural density one and lower and upper logarithmic densities $1/21$ and $2/7$. Each fixed reflection-parity sector has the same conclusions with its own unfolding. We also give dense finite-type variants and record the separate category and parameter-moment consequences of rational clustering.
\end{abstract}
\maketitle
\section{An explicit box and its spectral statistics}

Can a box with simple spectrum and finite-type side ratios have almost all of its neighbouring gaps far smaller than the mean? Rational boxes give clusters for an uninteresting reason: distinct lattice vectors have exactly the same energy. We keep the rational labels but separate the actual eigenvalues. At suitable cutoffs there are far fewer labels than levels, while levels sharing a label lie within a vanishing fraction of one mean spacing. A uniform estimate for integer quadratics makes this mechanism compatible with finite type.

\subsection{Spectrum, unfolding and conventions}
Throughout, $\NN=\{1,2,\ldots\}$. For $a=(a_1,\ldots,a_d)\in(0,\infty)^d$, put
\begin{equation}\label{eq:form}
 Q_a(m)=\sum_{i=1}^d a_im_i^2,\qquad m\in\NN^d.
\end{equation}
The Dirichlet Laplacian on the box $\Omega$ with side lengths $a_i^{-1/2}$ has eigenvalues $\pi^2Q_a(m)$. Let $\omega_d$ denote the volume of the Euclidean unit ball, and write
\begin{equation}\label{eq:weyl-factor}
 c_a=\frac{\omega_d}{2^d\sqrt{a_1\cdots a_d}},
 \qquad F_a(E)=c_aE^{d/2}.
\end{equation}
The unfolded levels are $x_m=F_a(Q_a(m))$, ordered with spectral multiplicity as $x_1\le x_2\le\cdots$.

For completeness, the counting normalization follows directly by dividing the lattice variables by $R$. The indicator of the positive-orthant ellipsoid
\[
 \{y_i>0:\textstyle\sum_i a_iy_i^2\le1\}
\]
is Riemann integrable, since its boundary has measure zero. Its volume is $c_a$, by a diagonal change of variables. Therefore
\begin{equation}\label{eq:weyl}
 \begin{gathered}
 \#\{m\in\NN^d:Q_a(m)\le R^2\}=c_aR^d+o(R^d),\\
 N_a(T):=\#\{i:x_i\le T\}\sim T.
 \end{gathered}
\end{equation}
The usual Weyl function of the actual eigenvalue $\lambda=\pi^2E$ is
\[
 \frac{\vol(\Omega)\omega_d}{(2\pi)^d}\lambda^{d/2}
 =c_aE^{d/2},
\]
so \eqref{eq:weyl-factor} includes the physical $\pi$-factor correctly.

For a fixed parity vector $\sigma\in\{0,1\}^d$, retain only $m_i\equiv\sigma_i\pmod2$. This is a reflection-parity sector of the Dirichlet spectrum. The lattice density is $2^{-d}$, so the sector has unfolding
\begin{equation}\label{eq:sector-unfolding}
 F_{a,\sigma}(E)=2^{-d}c_aE^{d/2}.
\end{equation}
More generally, a fixed residue class in $(\ZZ/k\ZZ)^d$ has leading constant $k^{-d}c_a$; the same Riemann-sum argument proves its Weyl law.

For any of these ordered spectra, define the empirical measure of successive unfolded gaps by
\begin{equation}\label{eq:gap-measure}
 \nu_N=\frac1{N-1}\sum_{i=1}^{N-1}\delta_{x_{i+1}-x_i}.
\end{equation}
For a bounded Borel set $B\subset\RR$, the ordered, off-diagonal pair statistic is
\begin{equation}\label{eq:pair-statistic}
 R_{2,T}(B)=\frac1T\#\{(i,j):i\ne j,\ x_i\le T,\ x_j-x_i\in B\}.
\end{equation}
Our lower bounds will use only pairs with both points below $T$, so they also apply under that more restrictive convention.

Let $U_T$ be uniform on $[0,T]$ and define the random-origin counting measure
\begin{equation}\label{eq:random-origin}
 \Xi_T=\sum_{i\ge1}\delta_{x_i-U_T}.
\end{equation}
Its randomness is entirely in the origin; the box and its spectrum remain fixed. We prove that, along the stated cutoffs, for each compact interval $B$ the probability of any point in $B$ tends to zero. This implies local vague convergence in probability to the empty counting measure.

A real number $z$ is of \emph{finite Diophantine type} if there are constants $C>0$ and $K<\infty$ such that
\begin{equation}\label{eq:finite-type}
 |z-p/q|\ge Cq^{-K}\qquad(p\in\ZZ,\ q\in\NN).
\end{equation}
Here the exponent is part of the hypothesis: existence of some finite exponent is much weaker than a bound with exponent close to two.

\subsection{The main example}
Define, once and for all,
\begin{equation}\label{eq:xi}
 q_j=2^{64\cdot8^{j-1}},\qquad
 \xi=\frac12+\sum_{j=1}^{\infty}\frac1{q_j}.
\end{equation}
Consider the three-dimensional box with side lengths
\begin{equation}\label{eq:box}
 (1,\xi^{-1/2},\xi^{-1}),
\end{equation}
whose energies divided by $\pi^2$ and unfolded levels are
\begin{equation}\label{eq:explicit-spectrum}
 Q(m)=m_1^2+\xi m_2^2+\xi^2m_3^2,
 \qquad x_m=c_\xi Q(m)^{3/2},
 \qquad c_\xi=\frac{\pi}{6\xi^{3/2}}.
\end{equation}

\begin{theorem}\label{thm:box}
The spectrum of \eqref{eq:box} is simple. Every pairwise squared side ratio satisfies \eqref{eq:finite-type} with exponent $K=8$; the optimal exponents are eight for $\xi^{\pm1}$ and four for $\xi^{\pm2}$. Its action Hamiltonian is real analytic with positive-definite Hessian on the positive action cone.

Set $R_j=q_j^{5/2}$, $T_j=c_\xi R_j^3$, and $N_j=N_a(T_j)$ for $a=(1,\xi,\xi^2)$. There is a constant $C$ such that, for all sufficiently large $j$,
\begin{equation}\label{eq:quantitative-collapse}
 \nu_{N_j}([0,Cq_j^{-1/2}])\ge1-Cq_j^{-1/2}.
\end{equation}
Consequently $\nu_{N_j}$ converges weakly to the point mass $\delta_0$. For every fixed $s>0$,
\begin{equation}\label{eq:pair-divergence-main}
 R_{2,T_j}([-s,s])\longrightarrow\infty,
 \qquad
 \PP\{\Xi_{T_j}([-s,s])>0\}\longrightarrow0.
\end{equation}
All these conclusions hold in each of the eight individual reflection-parity sectors, using its own unfolding and cutoff count.
\end{theorem}

The theorem gives strictly positive actual gaps whose empirical weak limit along a subsequence is concentrated at zero. It refutes the universal assertion that rational independence together with finite type of every squared side ratio forces exponential gaps in every fixed sector. It gives no positive-measure exceptional set and makes no assertion against a metric-generic gap law.

\subsection{Earlier results and the role of the construction}
The prediction of Berry and Tabor \cite{BerryTabor} concerns generic integrable systems; it is not a universal theorem for all finite-type parameters. A quantitative comparison is supplied by Kim, Marklof and Welsh \cite[Theorem~1.1]{KMW}: for a fixed three-dimensional box, Poisson pair correlation follows when every squared side ratio satisfies a Diophantine bound $|z-p/q|\ge Cq^{-\kappa-1}$ with $\kappa$ sufficiently close to one. The approximations to \eqref{eq:xi} satisfy $|\xi-p_j/q_j|\le2q_j^{-8}$. They therefore exclude every such lower bound with $\kappa<7$. In fact the scalar irrationality exponent of $\xi$ is exactly
eight by the lacunary-digit formula in \cite[\S1, (1)]{BKS}:
successive binary digit positions eventually have ratio eight.
For simultaneous approximation by polynomials, the construction in
the proof of \cite[Theorem~7.7, pp.~159--160]{BugeaudBook} is
stronger. In its notation take $n=k=1$, $d=7$ and the binary
positions $1,64,512,\ldots$ of \eqref{eq:xi}; the required
inequality is $7\cdot6>2\cdot8$. It gives $w_1(\xi)=w_2(\xi)=7$,
where $w_m$ is the exponent for nonzero integer polynomials of
degree at most $m$. Hence finite type of the squared side ratios
is itself an earlier consequence: any exponent strictly above
eight works, with an unspecified constant, by applying the
degree-two bound to the numerator of a rational approximation.
The supremal equality $w_2=7$ by itself does not guarantee a
uniform inequality at the exponent seven. Lemma~\ref{lem:polynomial}
gives such an effective endpoint estimate and a separate irreducible
quadratic estimate. Corollary~\ref{cor:ratios} distinguishes the
attained rational exponents of $\xi$ and $\xi^2$. The earlier
approximation results do not count clustered eigenvalues.
The example is outside the hypothesis of the pair theorem, not
outside its choice of statistic: (1.4)--(1.5) of \cite{KMW} allow
bounded intervals containing zero.

The same scalar arithmetic can behave differently in another model.
For the three-particle trigonometric Sutherland Hamiltonian, Lutsko's
Theorem~1 \cite{Lutsko2026} gives Poisson pair correlation in each
desymmetrized total-momentum sector for every finite-type coupling
$g>1$. This includes $g=1+\xi$, since adding an integer preserves
\eqref{eq:finite-type}. Its relative spectrum is a translated binary
$A_2$ form, not the homogeneous ternary form \eqref{eq:explicit-spectrum}.

The corresponding two-dimensional billiard problems use different scales. Eskin, Margulis and Mozes \cite[Theorem~1.7]{EMM} obtain the Poisson pair asymptotic on intervals not containing zero for flat two-tori under a simultaneous Diophantine condition on the coefficients of a binary form. Blomer, Bourgain, Radziwi\l\l{} and Rudnick \cite[Theorem~1.1]{BBRR} bound the \emph{minimum} among the first $N$ planar rectangular-billiard gaps by $O_{\varepsilon}(N^{-1+\varepsilon})$ when the squared aspect ratio is an irrational square root of a rational number. A single small gap cannot force any positive mass in an empirical gap measure. Here the dimension, the statistic and the role of the rational approximants all differ.

A stronger near-zero comparison is available in two dimensions.
For a simple rectangle normalized to $m^2+\alpha n^2$ with $\alpha>0$
of finite type, the rectangular case of Lindenstrauss, Mohammadi and
Wang \cite[Corollary~1.3(2)]{LMW} applies. In their notation $b=0$ and
$a^2=1/\alpha$ after determinant normalization; finite type gives the
required polynomial lower bound for $|a^2m+n|$ for nonzero integer
pairs (in a bounded-slope cone this follows by rational approximation;
outside it the bound is immediate). Their modified pair statistic omits
equal eigenvalues but allows intervals containing zero. Distinct
positive-quadrant levels contribute distinct unequal-energy pairs to this
count. The linear two-dimensional Weyl unfolding and the positive density
of this quadrant therefore give, at fixed $s>0$, a limsup at most $Cs$
for the proportion of internal unfolded gaps in $[0,s)$: each such gap
gives a near pair in the torus statistic. Here $C$ is independent of
$s$; the error may depend on the fixed interval. The same argument
works for any fixed positive-density parity sector with its own constant.
Letting $s\downarrow0$ shows that no subsequential weak gap law there
has an atom at zero. This uses the centered-interval estimate, not a
Poisson spacing theorem for rectangles.

Finite-type exceptional spectra have earlier precedents. Marklof's inhomogeneous quadratic-form results \cite{MarklofForms}, with the correction \cite{MarklofCorrection}, provide dense families of Diophantine shifts with divergent pair statistics along subsequences. The corrected exceptional set is dense, not of second Baire category in the ambient torus. The family, Diophantine condition and statistic there differ from the homogeneous box and gap conclusion here. The rational-resonance and Baire mechanisms themselves are established methods; the Baire divergence of box pair correlations is also recalled in \cite[\S1.1]{KMW}.

Blomer and Li \cite{BlomerLi} study correlations of random diagonal forms and explicitly discuss the obstruction from rational neighbourhoods to high-moment arguments. Their ternary quadratic comparison gives almost-everywhere pair statistics and a parameter-averaged triple statement; these do not supply the empirical gap limit in the present example. We derive the exact elementary clustering estimates we need, rather than deducing gaps from pair correlation. The point of the construction is the combination of an explicit homogeneous coefficient vector, a global finite-type bound, simple levels, quantitative gap collapse and a proof within each fixed parity sector.

The proof begins with a rational-cluster criterion valid in every dimension $d>2$. We then verify its two scale conditions for \eqref{eq:xi}. The last section separates dense finite-type variants from the category statement and records the corresponding obstruction to untrimmed parameter moments.

\section{Rational clusters at the mean-spacing scale}

Fix $d>2$ and $a\in(0,\infty)^d$. Use either all positive integer vectors or one fixed class in $(\ZZ/k\ZZ)^d$, with $k$ fixed. Let $c>0$ be its Weyl constant, so its unfolding is $F(E)=cE^{d/2}$ and its counting function satisfies \eqref{eq:weyl}.

Two dimensionless quantities control the argument. The ratio $D/R^{d-2}$ bounds the number of distinct rational labels per actual level; $\epsilon R^d$ bounds the diameter of one label group after unfolding. The first smallness condition counts how many gaps can escape the clusters. The second controls how short the other gaps must be. Neither requires the groups to be consecutive in the ordering.

\begin{theorem}\label{thm:clusters}
Suppose there are positive rational vectors $b_j$, integers $D_j\ge1$, and radii $R_j\to\infty$ such that
\begin{equation}\label{eq:cluster-hypotheses}
 D_jb_{j,i}\in\ZZ,\qquad
 \epsilon_j=\|a-b_j\|_\infty,\qquad
 \frac{D_j}{R_j^{d-2}}\to0,\qquad
 \epsilon_jR_j^d\to0.
\end{equation}
Put $T_j=cR_j^d$ and let $N_j$ count the actual unfolded levels up to $T_j$, including multiplicity. For constants depending only on the fixed coefficients and residue class, the following hold for all sufficiently large $j$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All but at most $CD_jR_j^2$ of the first $N_j-1$ gaps are at most $C\epsilon_jR_j^d$. In particular, $\nu_{N_j}\Rightarrow\delta_0$.
\item For every fixed $s>0$,
\begin{equation}\label{eq:cluster-pairs}
 R_{2,T_j}([-s,s])\ge c_1\frac{R_j^{d-2}}{D_j}-c_2\longrightarrow\infty.
\end{equation}
\item For every fixed $s>0$,
\begin{equation}\label{eq:cluster-origin}
 \PP\{\Xi_{T_j}([-s,s])>0\}
 \le C\frac{D_j}{R_j^{d-2}}\bigl(s+\epsilon_jR_j^d\bigr)
 \longrightarrow0.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Suppress the index $j$ for the estimates. Since $a$ is fixed and positive, $Q_a(m)\le R^2$ implies $\|m\|^2\le CR^2$. Therefore
\begin{equation}\label{eq:raw-cluster-error}
 |Q_a(m)-Q_b(m)|\le C\epsilon R^2.
\end{equation}
The hypotheses imply $\epsilon\to0$, so the rational comparison coefficients eventually lie in a fixed compact positive neighbourhood of $a$. Each label $Q_b(m)$ belongs to $D^{-1}\ZZ$ and lies in a bounded multiple of $[0,R^2]$. At most
\begin{equation}\label{eq:labels}
 M\le CDR^2
\end{equation}
different labels occur among the levels below the cutoff.

Group the actual levels according to these labels. By \eqref{eq:raw-cluster-error}, two levels in one group differ in raw energy by at most $C\epsilon R^2$. Since $d>2$, the derivative of $F(E)=cE^{d/2}$ is bounded by $CR^{d-2}$ on $[0,CR^2]$. Each group thus has unfolded diameter at most
\begin{equation}\label{eq:cluster-diameter}
 \delta=C\epsilon R^d.
\end{equation}
The actual number of points is $N\sim cR^d$, whereas $M/N\ll D/R^{d-2}\to0$.

The groups need not be consecutive in the ordered actual spectrum. To count gaps without assuming that, split the ordered levels at every successive gap greater than $\delta$. A fixed label group of diameter at most $\delta$ cannot meet two resulting components. Each component contains at least one group, and no group belongs to two components. Equivalently, assigning to each label the component containing it defines a surjection from the nonempty label groups onto the components. There are at most $M$ components and at most $M-1$ gaps greater than $\delta$. Hence
\begin{equation}\label{eq:gap-tail-bound}
 \nu_N((\delta,\infty))\le\frac{M-1}{N-1}
 \ll\frac D{R^{d-2}}.
\end{equation}
This proves the quantitative gap assertion even if the enclosing cluster intervals overlap. For a bounded continuous function $g$ on $[0,\infty)$, continuity at zero controls $g-g(0)$ on $[0,\delta]$, while \eqref{eq:gap-tail-bound} and boundedness control the remaining mass. This proves weak convergence to $\delta_0$.

For pair counts, let the group sizes be $n_1,\ldots,n_M$. Eventually $\delta<s$. All ordered distinct same-group pairs then contribute to $R_{2,T}([-s,s])$, with both points below $T$. Cauchy's inequality gives
\begin{equation}\label{eq:pair-cauchy}
 \sum_{u=1}^M n_u(n_u-1)\ge\frac{N^2}{M}-N.
\end{equation}
Divide by $T$, use $N/T\to1$ and \eqref{eq:labels}, and obtain \eqref{eq:cluster-pairs}.

For the random-origin assertion, retain all original points through $T+s$. A point beyond that cutoff cannot enter $[-s,s]$ after translation by any $U\in[0,T]$. The retained points satisfy \eqref{eq:raw-cluster-error}--\eqref{eq:cluster-diameter} with the same forms and denominator, after a harmless enlargement of the radius and constants: $F^{-1}(T+s)^{1/2}=O(R)$. There are still at most $CDR^2$ label groups, each of diameter at most $C\epsilon R^d$.

The origins that see a point from one group in $[-s,s]$ lie in an interval of length at most $2s+C\epsilon R^d$. A union bound over the groups, divided by $T=cR^d$, proves \eqref{eq:cluster-origin}. In particular the probability of any point on each fixed compact set tends to zero. For any finite collection of compactly supported continuous test functions their integrals are then zero with probability tending to one. Exhausting compact intervals proves local vague convergence in probability to the empty measure.
\end{proof}

\begin{remark}\label{rem:mean}
The empty local limit is compatible with the Weyl mean. For every fixed bounded interval $B\subset[-s,s]$, Fubini gives
\begin{equation}\label{eq:mean-intensity}
 \EE\Xi_T(B)=\frac1T\sum_i|[0,T]\cap(x_i-B)|\longrightarrow |B|.
\end{equation}
Indeed, every point in $[s,T-s]$ contributes exactly $|B|/T$, and all contributors lie below $T+s$. The upper and lower counts in \eqref{eq:weyl} squeeze the limit. Thus rare origins encounter increasingly large clusters; the local counts are not uniformly integrable. Similarly, \eqref{eq:weyl} implies $x_N/N\to1$, so the average of the first $N-1$ gaps tends to one even along a subsequence for which their empirical weak limit is $\delta_0$.
\end{remark}

The sampling rule is essential. In the setting of
Theorem~\ref{thm:clusters}, choose one of the $N_j$ actual levels
uniformly and root the point measure at it, instead of at a uniform
unfolded coordinate. Put $K_j=R_j^{d-2}/D_j\to\infty$.
For any positive integers $m_j=o(K_j)$, with probability tending to
one there are at least $m_j$ actual levels, including the root, within
distance $C\epsilon_jR_j^d$ of it. Indeed, fewer than $m_j M$ levels
can belong to rational-label groups of size less than $m_j$, where
$M/N_j=O(1/K_j)$ by \eqref{eq:labels}. Every other group has the
required size and diameter, irrespective of whether it is contiguous
in the ordered spectrum. Thus the rooted laws are not tight on
locally finite point measures: each fixed neighbourhood of the root
contains a count tending to infinity in probability, in contrast to
the empty uniform-origin limit. For each fixed integer $k\ge2$ this also gives an
ordered distinct $k$-tuple lower bound: at least half the levels
belong to groups of size at least $N_j/(2M)$, where $M$ is the
number of nonempty groups. Each such level roots
$\gg_k K_j^{k-1}$ ordered tuples whose other $k-1$ levels are all in
its own shrinking neighbourhood. After division by $T_j$ the same
lower bound holds for the anchored $k$-correlation in any fixed
symmetric window of positive radius. For a fixed positive-length
interval $B$ at a uniform coordinate origin, put $Z=\Xi_{T_j}(B)$.
By \eqref{eq:mean-intensity} and \eqref{eq:cluster-origin},
$\EE Z\to|B|$ but $\PP(Z>0)=O_B(K_j^{-1})$.
H\"older on $\{Z>0\}$ gives $\EE Z^p\gg_{B,p}K_j^{p-1}$ for
every fixed real $p>1$. These are lower bounds, not exact moment
asymptotics. The same arguments use the levels within each
individual fixed residue class and its own cutoff count.

\begin{corollary}\label{cor:threshold}
If there are rational approximants with common denominators $D_j\to\infty$ and errors $\epsilon_j\ll D_j^{-w}$, where
\begin{equation}\label{eq:approximation-threshold}
 w>\frac d{d-2},
\end{equation}
then Theorem~\ref{thm:clusters} applies at a suitable sequence of radii.
\end{corollary}
\begin{proof}
Choose $\gamma$ with $(d-2)^{-1}<\gamma<w/d$ and put $R_j=D_j^\gamma$. Then $D_j/R_j^{d-2}\to0$ and $\epsilon_jR_j^d\to0$.
\end{proof}

For fixed approximants with $D_j\to\infty$ and $\epsilon_j>0$,
there is also an exact test for the existence of radii in
\eqref{eq:cluster-hypotheses}:
\[
 \epsilon_j D_j^{d/(d-2)}\longrightarrow0.
\]
Necessity follows by multiplying $\epsilon_jR_j^d$ by
$(D_j/R_j^{d-2})^{d/(d-2)}$. Conversely choose
$R_j=(D_j/\epsilon_j)^{1/(2d-2)}$; both error terms then equal
$(D_j^d\epsilon_j^{d-2})^{1/(2d-2)}$, which tends to zero.
Thus a little-$o$ gain at the borderline exponent suffices, even
when no fixed power improvement is available. This equivalence
concerns these two bounds for the given approximants; it is not
a necessary arithmetic condition for an actual spectrum to cluster.
 In dimension two its first scale condition would require $D_j\to0$, so this construction does not yield a two-dimensional analogue.

\section{The coefficient and the fixed box}

\subsection{A global approximation bound}
The sequence in \eqref{eq:xi} satisfies $q_{j+1}=q_j^8$ and $1/2<\xi<1$. Put
\begin{equation}\label{eq:approximants}
 r_j=\frac12+\sum_{i=1}^j\frac1{q_i}=\frac{p_j}{q_j}.
\end{equation}
This fraction is reduced. Its denominator is a power of two, and its numerator is odd: every contribution to that numerator except the last summand is even. The remaining series gives
\begin{equation}\label{eq:tail}
 q_j^{-8}\le\xi-r_j\le2q_j^{-8}.
\end{equation}
These good approximations will create clusters. To prove finite type, however, we must also control every other rational approximation. The following uniform polynomial bound does so.

\begin{lemma}\label{lem:polynomial}
There is an effective $c_*>0$ such that every nonzero
$P\in\ZZ[X]$ of degree at most two and height
$H=\max_i|[X^i]P|\ge1$ satisfies
\begin{equation}\label{eq:polynomial-bound}
 |P(\xi)|\ge c_* H^{-7}.
\end{equation}
This exponent is attained in the sense that along a sequence of
linear polynomials of unbounded height the reverse inequality holds
up to a constant. For irreducible quadratics one has the stronger bound
$|P(\xi)|\gg H^{-16/7}$; optimality in this subclass is not asserted.
\end{lemma}
\begin{proof}
First take integers $a,b$ with $b\ge1$ and choose the first
$q_j$ with $q_j^7\ge4b$. Then $q_j\le q_1(4b)^{8/7}$. If
$a/b\ne r_j$, rational separation and \eqref{eq:tail} yield
\[
 |\xi-a/b|\ge (bq_j)^{-1}-2q_j^{-8}
          \ge (2bq_j)^{-1}\gg b^{-15/7}.
\]
If $a/b=r_j$, the reduced denominator $q_j$ divides $b$, and
$|\xi-a/b|\ge q_j^{-8}\ge b^{-8}$. Thus
$|\xi-a/b|\ge c_1b^{-8}$ for all $a,b$, with
$c_1=(2q_1 4^{8/7})^{-1}$. Multiplication by $b$ shows
$|L(\xi)|\ge c_1 H(L)^{-7}$ for integer linear forms; nonzero
constants cause no difficulty. The forms $q_jX-p_j$ show the
reverse bound along their heights $q_j$.

If $P(X)=AX^2+BX+C$ is irreducible over $\QQ$, take the first
$Q=q_j$ with $Q^6\ge12H$. Since $P(r_j)\ne0$ and
$|P'|\le3H$ on $[0,1]$, we always have
\[
 |P(\xi)-P(r_j)|\le6HQ^{-8}\le\tfrac12 Q^{-2},
 \qquad |P(\xi)|\ge\tfrac12Q^{-2}.
\]
This suffices if $j=1$. Otherwise put $q=q_{j-1}$, $p=p_{j-1}$,
so $Q=q^8$, $r_j=n/Q$ with $n=pq^7+1$, and $q^6<12H$.
If $H\ge q^7/6$, the last bound gives
$|P(\xi)|\ge\tfrac12(6H)^{-16/7}$. If $H<q^7/6$, the
two successive truncations give more information. The integer
$T=Q^2P(n/Q)$ satisfies
\[
 T=A+q^7(U+q^7K),\quad U=2Ap+Bq,\quad K=Ap^2+Bpq+Cq^2\ne0.
\]
If $T=A$, then $q\mid 2Ap$ and hence $q/2\mid A$, since $q$
is a power of two and $p$ is odd. Thus $q/2\mid K$, and
$|U|=q^7|K|\ge q^8/2$. This contradicts $|U|\le3Hq<q^8/2$.
So $T-A$ is a nonzero multiple of $q^7$ and $|T|\ge q^7-H$.
Subtracting the error $6Hq^{-64}$ gives
$|P(\xi)|\ge\tfrac12q^{-9}\ge\tfrac12(12H)^{-3/2}$.
In all cases $|P(\xi)|\ge c_2 H^{-16/7}$; for the specified
$q_1=2^{64}$ one may take $c_2=(2q_1^2)^{-1}$.

Finally write a reducible quadratic as $tL_1L_2$ in primitive integer
linear factors, $t\in\ZZ\setminus\{0\}$. For two linear polynomials,
$H(L_1)H(L_2)\le 2H(L_1L_2)$. To see this write their coefficient
pairs as $(a,b),(c,d)$. If the two maxima are both leading or both
constant, an endpoint coefficient suffices. In the cross case, say
$|ad|=H(L_1)H(L_2)$, either $|ad+bc|\ge|ad|/2$ or $|bc|>|ad|/2$,
in which case $|b|\le |a|$ gives $|ac|>|ad|/2$. Thus the linear
estimate on the two factors gives
$|P(\xi)|\ge 2^{-7}c_1^2 |t|^8 H^{-7}$.
One may take $c_*=\min(c_1,c_2,2^{-7}c_1^2)$.
\end{proof}

In particular, $1,\xi,\xi^2$ are linearly independent over $\QQ$.
For the four squared side ratios the sharp rational exponents are
not all the same.

\begin{corollary}\label{cor:ratios}
For $z=\xi,\xi^{-1}$ take $e=8$; for $z=\xi^2,\xi^{-2}$ take
$e=4$. With a constant depending only on $z$,
\begin{equation}\label{eq:ratio-bound}
 |z-p/q|\gg_z q^{-e}\qquad(p\in\ZZ,\ q\in\NN).
\end{equation}
In each case there are reduced fractions of unbounded denominator
attaining $|z-p/q|\ll_z q^{-e}$.
\end{corollary}
\begin{proof}
The linear part of Lemma~\ref{lem:polynomial} gives the bound for
$\xi$; the reduced truncations $p_j/q_j$ attain it. For $\xi^2$
it suffices to consider reduced positive $p/q$ in a fixed compact
neighbourhood of $\xi^2$. If $p/q$ is not a rational square, the
quadratic $qX^2-p$ is irreducible over $\QQ$ and has height $O(q)$.
Dividing the irreducible-quadratic estimate by $q$ yields
$|\xi^2-p/q|\gg q^{-23/7}$. Otherwise $p/q=(m/n)^2$ with $m/n$ positive
and reduced, so $q=n^2$ and
\[
 |\xi^2-(m/n)^2|=(\xi+m/n)|\xi-m/n|\gg n^{-8}=q^{-4}.
\]
The reduced squares $p_j^2/q_j^2$ attain this exponent by
\eqref{eq:tail}. Unreduced denominators only weaken a lower bound.
For either positive number, rational inversion preserves the asserted
two-sided exponent: near its reciprocal the inverted numerator and
denominator are comparable, and inversion changes the error by a
bounded factor bounded away from zero.
\end{proof}

\subsection{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{thm:box}]
An equality of two energies gives
\begin{equation}\label{eq:simplicity}
 (m_1^2-n_1^2)+(m_2^2-n_2^2)\xi
 +(m_3^2-n_3^2)\xi^2=0.
\end{equation}
Lemma~\ref{lem:polynomial} forces every integer coefficient to vanish. All coordinates are positive, so $m=n$. Thus the actual spectrum is simple; neither zero gaps nor sign multiplicities are present. The pairwise squared side ratios of \eqref{eq:box} belong to the set in Corollary~\ref{cor:ratios}, which proves their finite-type bounds.

Up to a fixed normalization of the actions, the classical action Hamiltonian is
\[
 H(I)=I_1^2+\xi I_2^2+\xi^2I_3^2.
\]
The actions are independent and Poisson-commute on the positive action cone. The function $H$ is real analytic, with positive-definite Hessian
$2\operatorname{diag}(1,\xi,\xi^2)$. It also satisfies the usual isoenergetic nondegeneracy condition away from $I=0$: the Schur complement gives
\begin{equation}\label{eq:bordered-hessian}
 \det\begin{pmatrix}0&(\nabla H)^{\mathsf T}\\
                     \nabla H&\operatorname{Hess}H\end{pmatrix}
 =-2H(I)\det(\operatorname{Hess}H)\ne0.
\end{equation}
These are statements in action coordinates for the specified billiard and its exact Dirichlet spectrum; no smoothness of the rectangular boundary is required.

For clustering, use
\begin{equation}\label{eq:explicit-cluster-data}
 b_j=(1,r_j,r_j^2),\qquad D_j=q_j^2,
 \qquad R_j=q_j^{5/2}.
\end{equation}
The denominator $D_j$ clears each coordinate of $b_j$. Since $\xi+r_j<2$, \eqref{eq:tail} yields
\begin{equation}\label{eq:explicit-errors}
 \epsilon_j=\|(1,\xi,\xi^2)-b_j\|_\infty\le4q_j^{-8},
 \qquad \frac{D_j}{R_j}=q_j^{-1/2},
 \qquad \epsilon_jR_j^3\le4q_j^{-1/2}.
\end{equation}
Theorem~\ref{thm:clusters} applies with raw cutoff $R_j^2=q_j^5$ and unfolded cutoff $T_j=c_\xi R_j^3$. Its gap estimate gives \eqref{eq:quantitative-collapse}, and its pair and random-origin estimates give \eqref{eq:pair-divergence-main}.

In a reflection-parity sector, both the leading count and the unfolding constant are divided by eight. The rational-label count and diameter estimates still hold for the retained vectors. Thus \eqref{eq:explicit-errors} has the same powers, and Theorem~\ref{thm:clusters} proves each assertion with the sector's own $T_j$ and $N_j$. The constants may be chosen simultaneously over the eight sectors.
\end{proof}

The rare gaps in \eqref{eq:quantitative-collapse} carry almost all
the unfolded length. Indeed $N_a(T)\sim T$ implies
$x_{N_j}/N_j\to1$, so that the mean of the first $N_j-1$ gaps
tends to one. Those gaps of length at most $Cq_j^{-1/2}$ contribute
at most $Cq_j^{-1/2}$ to this mean. The remaining fraction is at
most $Cq_j^{-1/2}$, but contributes $1-o(1)$. Consequently the
largest of these actual gaps is at least a constant times
$q_j^{1/2}$. This is a subsequential lower bound, not an asserted
asymptotic or a conclusion for generic boxes.

\begin{remark}\label{rem:smooth-unfolding}
The clustering mechanism also survives ordinary smooth Weyl corrections. More precisely, suppose an alternative unfolding $\widetilde F$ is eventually increasing, satisfies $\widetilde F(E)\sim cE^{d/2}$, and has derivative $O(R^{d-2})$ on $[E_0,CR^2]$, for every fixed $C$ and all large $R$. Remove the finitely many levels below $E_0$. The proof of Theorem~\ref{thm:clusters} uses only the leading counting normalization, the rational-label bound and that derivative estimate; all three remain valid. The same conclusion follows at cutoffs $\widetilde F(R_j^2)$. This argument does not require the correction $\widetilde F-F$ to tend to zero on the unfolded scale.
\end{remark}

\begin{proposition}\label{prop:joint-obstruction}
For every common denominator $D\ge1$, and integers $a,b$, put
$e=\max(|\xi-a/D|,|\xi^2-b/D|)$. Then $e\gg D^{-4}$; the
denominators $D=q_j^2$ attain $e\ll D^{-4}$. In particular,
\[
 \max\{D/R,eR^3\}\gg R^{-1/5}.
\]
The balanced rate $q_j^{-1/2}=R_j^{-1/5}$ in
\eqref{eq:explicit-errors} is therefore optimal for this pair of
clustering estimates. This is not an optimality claim for the true
gap sizes.
\end{proposition}
\begin{proof}
It suffices to consider $e<1$. Then
$|a^2-Db|\le C D^2e$ for an absolute constant $C$, by inserting
$D^2\xi^2$. If this integer is nonzero, $e\gg D^{-2}$. Otherwise,
write $a/D=m/n$ in lowest terms. Since $b/D=m^2/n^2$, one has
$n^2\mid D$. The linear approximation bound gives
$e\ge|\xi-m/n|\gg n^{-8}\ge D^{-4}$. The truncations attain the
order by \eqref{eq:explicit-errors}. Finally, if $D\ge R^{4/5}$ then
$D/R\ge R^{-1/5}$; otherwise $eR^3\gg D^{-4}R^3\ge R^{-1/5}$.
\end{proof}
In the standard notation of simultaneous approximation this gives
$\lambda_2(\xi)=3$. At the level of supremal exponents the equality
was already implied by $w_1(\xi)=w_2(\xi)=7$ and the inequalities in
\cite[Lemma~1 and Proposition~1]{BugeaudPowers}. The effective
endpoint inequality above and its use at the spectral cutoff are
what is needed for the stated optimality comparison. The older
supremal equality already supplies some clustering scales: for
every $2<\lambda<3$ it gives infinitely many $D$ with simultaneous
coordinate error $e<D^{-1-\lambda}$, to which
Corollary~\ref{cor:threshold} applies. That deduction uses the
spectral counting criterion and does not identify the balanced
cutoffs or the blocks below.

\subsection{How often do the collapsed cutoffs occur?}
\begin{corollary}\label{cor:cutoff-density}
For the box \eqref{eq:box}, put $t_j=\log q_j$ and
\[
 I_j=[q_j^2t_j,\ q_j^{8/3}/t_j],\qquad \mathcal B=\bigcup_j I_j .
\]
Along every sequence $R\to\infty$ in $\mathcal B$, all three conclusions of
Theorem~\ref{thm:clusters} hold at $T=cR^3$, simultaneously for the full
spectrum and each of the eight fixed sectors, with their respective $c$.
The explicitly specified set $\mathcal B$ has lower and upper logarithmic
densities $1/21$ and $2/7$, and ordinary lower and upper densities $0$
and $1$. The same densities hold for the corresponding blocks of counting
indices in each spectrum. In particular, the empirical gaps cannot have
an exponential limit even after excluding a set of indices of natural
density zero.
\end{corollary}
\begin{proof}
On $I_j$ one has $D_j/R\le 1/t_j$ and $\epsilon_jR^3\le 4/t_j^3$ by
\eqref{eq:explicit-errors}. The estimates in Theorem~\ref{thm:clusters}
are uniform in these two quantities; equivalently apply the theorem to
any chosen sequence of radii in the intervals. The sharper balanced
rate in \eqref{eq:quantitative-collapse} is not claimed throughout a band.

Under $x=\log R$, the endpoints are $2t_j+\log t_j$ and
$(8/3)t_j-\log t_j$. The logarithmic density up to $R$ is the fraction of
$[0,\log R]$ covered by the transformed bands. This fraction increases
on each band and decreases in each intervening interval. Since
$t_{j+1}=8t_j$, the total lengths of the completed bands strictly before
band $j$, and through band $j$, are respectively
$(2/3)t_j/7+o(t_j)$ and $(2/3)(8/7)t_j+o(t_j)$:
the $\log t_i$ margins cost only $O(j^2)$. Division by the respective
endpoint gives the asserted logarithmic densities. In the original
radius coordinate each lower endpoint is negligible relative to its
upper endpoint, and each upper endpoint is negligible relative to the
next lower endpoint. These two comparisons give the ordinary densities.

In each fixed spectrum let $n(R)$ count levels at raw energy $\le R^2$.
Take integer blocks $n(\inf I_j)<n\le n(\sup I_j)$. Simplicity ensures
every such index is realized by a radius in $I_j$. By \eqref{eq:weyl},
$\log n(R)=3\log R+\log c+o(1)$. The harmonic mass of an integer block
$(A,B]$ is $\log(B/A)+O(A^{-1})$. Thus in the preceding length calculation
the leading terms are all multiplied by three, while total endpoint
errors are $O(j)=o(t_j)$; the ordinary endpoint comparisons also persist.
A density-one set of indices meets arbitrarily late blocks, along which
the gap law tends to $\delta_0$, not the exponential law.
\end{proof}
These densities concern guaranteed blocks of cutoffs for a fixed box.
They do not describe all possible collapse cutoffs, or the density of
exceptional box parameters.

\subsection{Dense finite-type variants}
\begin{proposition}\label{prop:dense}
The normalized positive coefficient plane contains a dense countable family of rationally independent vectors for which every pairwise ratio is of finite Diophantine type and all conclusions of Theorem~\ref{thm:clusters} hold in dimension three, both for the full spectrum and in each parity sector.
\end{proposition}
\begin{proof}
Take
\begin{equation}\label{eq:affine-family}
 a=(1,A+B\xi,C+E\xi^2),
 \qquad A,B,C,E\in\QQ,\quad BE\ne0,
\end{equation}
with the last two coordinates positive. Such vectors are dense: choose $B,E$ nonzero rational and small, then choose rational $A,C$ near any prescribed positive coordinates. An integer relation among the entries expands into a relation among $1,\xi,\xi^2$; Lemma~\ref{lem:polynomial} and $BE\ne0$ force it to be trivial. The spectrum is therefore simple by the argument in \eqref{eq:simplicity}.

To check every ratio, let $L_1(X)=1$, $L_2(X)=A+BX$ and $L_3(X)=C+EX^2$. Their distinct degrees and nonzero leading coefficients make them linearly independent over $\QQ$. For $i\ne j$, approximate the fixed positive number $z=L_i(\xi)/L_j(\xi)$ by $p/q$. If the error is less than one, then $|p|=O(q)$, with a constant depending on $z$. Clear the fixed rational denominators in $qL_i(X)-pL_j(X)$ to obtain an integer polynomial $P$ of degree at most two and height $O(q)$. It is nonzero by the linear independence of the $L_i$. Lemma~\ref{lem:polynomial}, divided by the fixed denominator factor times $q|L_j(\xi)|$, gives $|z-p/q|\gg q^{-8}$. For errors at least one the same lower bound follows after reducing the constant. This proves finite type for every ratio and hence for every squared side ratio of the associated box.

Replace $\xi$ by $r_j$ in \eqref{eq:affine-family}. The resulting rational vectors are eventually positive, have common denominator $D_0q_j^2$ for a fixed integer $D_0$, and differ from $a$ by $O(q_j^{-8})$. Choosing $R_j=q_j^{5/2}$ again gives both limits in \eqref{eq:cluster-hypotheses}. Theorem~\ref{thm:clusters} applies to the full spectrum and each parity sector.

There are countably many rational quadruples $(A,B,C,E)$, so this dense family is countable and has Lebesgue measure zero. No positive-measure exceptional set follows from the construction.
\end{proof}

\section{Category and untrimmed parameter moments}

The rational-cluster mechanism gives two further consequences. We include their elementary proofs to distinguish a category statement from the finite-type construction and to identify the precise obstruction to averaging unbounded correlations. These are supporting forms of established rational-resonance arguments, not claims that those general mechanisms are new.

\subsection{A category statement with a different Diophantine scope}
\begin{proposition}\label{prop:baire}
For $d>2$, the normalized positive coefficient domain
\[
 \mathcal A_d=\{(1,a_2,\ldots,a_d):a_i>0\}
\]
contains a residual set of rationally independent vectors whose empirical unfolded gap measures converge to $\delta_0$ along a subsequence. The same index subsequence may be chosen for the full spectrum and all the finitely many reflection-parity sectors.
\end{proposition}
\begin{proof}
At a rational coefficient vector with common denominator $D$, the first $N$ levels, where $N\asymp R^d$, occupy at most $O(DR^2)$ distinct energy values. The proportion of nonzero successive gaps is therefore $O(DR^{2-d})\to0$. This holds for the full spectrum and for every parity sector, each with its own Weyl constant. At such a rational vector, for any fixed $k\ge2$ all these systems have more than $1-1/k$ of their first $N-1$ gaps equal to zero whenever $N$ is sufficiently large.

The ordered initial levels and their unfolded gaps depend continuously on the coefficients at any fixed finite index. To see that only finitely many vectors are involved locally, restrict the coefficients to a compact positive neighbourhood, so they are bounded below by a positive constant. Finitely many fixed lattice vectors provide a common upper bound for the $N$th energy in each sector. Any vector that can enter these initial segments then has uniformly bounded norm. The required ordered levels are order statistics of finitely many continuous functions, and the Weyl constants are continuous as well.

For $k\ge2$, let $U_k$ be the union over $N\ge k$ of the coefficient sets for which, simultaneously in the full spectrum and all parity sectors, more than $1-1/k$ of the first $N-1$ unfolded gaps are less than $1/k$. These are strict conditions on finitely many continuous gaps, so $U_k$ is open. It is dense because every open parameter set contains a positive rational vector, and that vector satisfies all the conditions at the same sufficiently large $N$.

The positive coefficient domain is a Baire space. Thus $\bigcap_{k\ge2}U_k$ is residual. For each parameter in this intersection, choose $N_k\ge k$ satisfying the defining conditions. Then $N_k\to\infty$; passing to an increasing subsequence if desired, the bound on the fraction of gaps outside $[0,1/k)$ proves weak convergence to $\delta_0$ for all the systems simultaneously.

Finally remove the countably many hyperplanes given by nonzero integer relations among $1,a_2,\ldots,a_d$. Each is closed with empty interior in the domain, so the remaining set is still residual. Rational independence gives simple spectra, as in \eqref{eq:simplicity}.
\end{proof}

This proof is the usual rational-resonance Baire argument. Its relation to the corrected category statement for shifted forms in \cite{MarklofForms,MarklofCorrection} and the box-pair discussion in \cite{KMW} is methodological; it does not identify their parameter families with this one.

Density and category give different kinds of exceptional sets. A countable dense family can consist entirely of finite-type parameters while being disjoint from a residual set. In particular there is no finite-type conclusion in Proposition~\ref{prop:baire}. Indeed, finite-type real numbers form a meagre set. For fixed positive integers $M,K$, the set
\[
 \{z\in\RR:|z-p/q|\ge M^{-1}q^{-K}
        \text{ for all }p\in\ZZ,\ q\in\NN\}
\]
is closed and has empty interior: every interval contains a rational number excluded by its own exact approximation. Taking the countable union over $M,K$ gives all finite-type numbers and remains meagre. Requiring even one coordinate in $\mathcal A_d$ to belong to such a set is likewise meagre, since the inverse images of those closed nowhere-dense subsets under a coordinate projection are closed with empty interior. Proposition~\ref{prop:dense} supplies a dense finite-type family by an explicit different argument; it does not supply a residual finite-type family.

\subsection{Rare resonances and averaged correlations}
Let $d>2$, fix $s>0$, and let $\Omega\subset(0,\infty)^{d-1}$ be a measurable neighbourhood of $(1,\ldots,1)$. Write $\theta=(a_2,\ldots,a_d)$ and $Q_\theta=Q_{(1,a_2,\ldots,a_d)}$, with unfolding $F_\theta$ from \eqref{eq:weyl-factor}. For a fixed integer $\ell\ge2$, let $\mathcal T_{\ell,R}(\theta)$ consist of the ordered tuples of pairwise distinct vectors $m_1,\ldots,m_\ell\in\NN^d$ satisfying
\[
 \begin{aligned}
 Q_\theta(m_i)&\le R^2 &&(1\le i\le\ell),\\
 |F_\theta(Q_\theta(m_i))-F_\theta(Q_\theta(m_1))|&\le s
     &&(2\le i\le\ell).
 \end{aligned}
\]
Define the normalized correlation count by
\begin{equation}\label{eq:moment-count}
 \mathcal C_{\ell,R}(\theta)=R^{-d}\#\mathcal T_{\ell,R}(\theta).
\end{equation}
The count is over ordered tuples of lattice vectors. It is measurable in the parameters, since each finite-cutoff condition is a Borel inequality and the underlying lattice is countable.

\begin{proposition}\label{prop:moments}
For fixed $d>2$ and $\ell\ge2$,
\begin{equation}\label{eq:first-moment-obstruction}
 \int_\Omega\mathcal C_{\ell,R}(\theta)\,d\theta
 \gg R^{(d-2)(\ell-1)-d(d-1)}.
\end{equation}
For every bounded measurable target function $g$ on $\Omega$,
\begin{equation}\label{eq:second-moment-obstruction}
 \int_\Omega|\mathcal C_{\ell,R}(\theta)-g(\theta)|^2\,d\theta
 \gg R^{2(d-2)(\ell-1)-d(d-1)}
\end{equation}
for all sufficiently large $R$. The constants may depend on $d,\ell,s,\Omega$ and, in the second estimate, $g$.
\end{proposition}
The two exponents have the same origin: a cube of volume $\asymp R^{-d(d-1)}$ carries a correlation of size at least $R^{(d-2)(\ell-1)}$. Squaring the integrand doubles the growth exponent, not the exponent of the cube's volume.

\begin{proof}
Restrict the parameter integral to the cube
\begin{equation}\label{eq:shrinking-cube}
 \|\theta-(1,\ldots,1)\|_\infty\le cR^{-d},
\end{equation}
where $c>0$ is fixed and sufficiently small. This cube lies in $\Omega$ for large $R$ and has volume comparable to $R^{-d(d-1)}$.

Take the $N\asymp R^d$ positive lattice vectors with $\sum_i m_i^2\le R^2/4$. Throughout \eqref{eq:shrinking-cube} these vectors remain below the actual cutoff $Q_\theta(m)\le R^2$. Partition them by the integer label $\sum_i m_i^2$, using at most $M=O(R^2)$ labels. Two vectors with the same label have raw-energy difference at most $CcR^{2-d}$. Uniformly in the cube, the derivative of $F_\theta$ on the relevant energy range is $O(R^{d-2})$. Thus each same-label group has unfolded diameter at most $C'c$, which is at most $s$ once $c$ is chosen small enough.

Discard groups with fewer than $2\ell$ points. Together they contain at most $2\ell M=o(N)$ points because $d>2$. If $n_r\ge2\ell$ is the size of a remaining group, its number of ordered distinct $\ell$-tuples is
\[
 (n_r)_\ell=n_r(n_r-1)\cdots(n_r-\ell+1)\ge(n_r/2)^\ell.
\]
The remaining groups contain at least $N/2$ points for large $R$. H\"older's inequality, with at most $M$ groups, gives
\begin{equation}\label{eq:falling-factorial-bound}
 \sum_r(n_r)_\ell\ge2^{-\ell}\sum_r n_r^\ell
 \gg\frac{N^\ell}{M^{\ell-1}}.
\end{equation}
Every tuple counted here contributes to \eqref{eq:moment-count}. After division by $R^d$, we obtain the uniform lower bound
\begin{equation}\label{eq:local-moment-growth}
 \mathcal C_{\ell,R}(\theta)\gg R^{(d-2)(\ell-1)}
\end{equation}
throughout the shrinking cube. Integration over its volume proves \eqref{eq:first-moment-obstruction}.

Since $(d-2)(\ell-1)>0$, the lower bound in \eqref{eq:local-moment-growth} eventually exceeds $2\|g\|_\infty$. On the cube,
$|\mathcal C_{\ell,R}-g|\ge\mathcal C_{\ell,R}/2$.
Square this lower bound before integrating over the cube; its volume then yields \eqref{eq:second-moment-obstruction}.
\end{proof}

In dimension three the first integral is bounded below by a constant times $R^{\ell-7}$ and therefore diverges for $\ell\ge8$. The squared-deviation integral is bounded below by a constant times $R^{2\ell-8}$ and diverges for $\ell\ge5$. At zero exponent these bounds do not imply divergence. No sharp threshold is asserted.

These estimates concern untrimmed parameter averages, where the shrinking neighbourhoods of rational forms are still included. They do not refute almost-everywhere Poisson behaviour: the resonant neighbourhoods have vanishing parameter measure. They do prevent an all-orders argument based on convergence of these unrestricted averaged moments. Rational neighbourhoods and their obstruction to high moments are also discussed in \cite[Introduction]{BlomerLi}; the exponents above follow directly from the displayed counting argument. A proof based on bounded Laplace functionals, or one that removes resonant regions and controls their probability separately, is not ruled out by Proposition~\ref{prop:moments}.

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}